\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,65,97}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdftitle={Positive sectional curvature on S2 times HP2 and S2 times OP2},
  pdfauthor={Kefeng Liu and Hao Xu}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{Positive sectional curvature on\\
\(S^2\times\mathbb{HP}^2\) and \(S^2\times\mathbb{OP}^2\)}
\author{Kefeng Liu \and Hao Xu}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{abstract}
We construct real analytic metrics of strictly positive sectional
curvature on \(S^2\times\mathbb{HP}^2\) and \(S^2\times\mathbb{OP}^2\).
In each case the first projection is a Riemannian submersion onto
a two-sphere arbitrarily close to the unit round sphere. We reduce
the curvature estimate to a quadratic inequality on the tangent
moments of the isometry group. Quaternionic singular values settle
the first case. For the Cayley plane, an exact rational calculation
leaves a seven-dimensional kernel. We use the roots of \(F_4\) to
show that this kernel contains no nonzero tangent moment.
\end{abstract}

\section{The two products}

\begin{theorem}\label{main}
Let \(F\) be \(\mathbb{HP}^2\) or \(\mathbb{OP}^2\). In every
\(C^\infty\) neighborhood of the unit round metric on \(S^2\) there
exists a metric \(g_\rho\) such that the standard smooth product
\(S^2\times F\) admits a real analytic metric of strictly positive
sectional curvature for which
\[
        \operatorname{pr}_1\colon S^2\times F\longrightarrow (S^2,g_\rho)
\]
is a Riemannian submersion.
\end{theorem}

For the product of the symmetric metrics, the planes of zero
sectional curvature are precisely the mixed planes. To obtain strict
positivity we must also control nearby planes in which both spanning
vectors tilt. In our earlier work on products of spheres~\cite{LX23,LX4},
we used a connection, a deformation of the base and a correction to
the metric on the shrinking fibers.
For a round sphere fiber, a tangent vector \(v\) at \(y\) enters the
calculation through the simple bivector \(y\wedge v\).
For either projective plane, we replace this bivector by the linear
functional
\[
              A\longmapsto \gamma_y(A^\#(y),v)
\]
on the Lie algebra of the isometry group. Here \(\gamma\) is the
symmetric metric and \(A^\#\) is the infinitesimal action. We call
this functional the tangent moment of \((y,v)\). In both examples,
the tangent moments form a proper closed cone. This restriction on
the directions to be tested is essential to the proof.

Proposition~\ref{test} reduces the curvature of arbitrary planes
to an inequality along lifted base geodesics. In
Sections~\ref{base}--\ref{reduction} we extend the construction
of~\cite[Sections 2--4]{LX4} to homogeneous fibers. Two rotations
enter the estimate. The faster one gives a quadratic lower bound that
degenerates in certain directions. The motion of the base controls
part of this degeneracy, leaving a test on a linear subspace of the
Lie algebra. By equivariance we can perform this last test at one
fixed unit vector in \(\mathbb R^3\) (Corollary~\ref{more}).
For \(\mathbb{HP}^2\) the subspace contains no nonzero tangent moment.
For \(\mathbb{OP}^2\) it has dimension \(33\). On it the second
derivative of an invariant quadratic form is positive semidefinite
of rank \(26\). We show that its kernel misses every nonzero tangent
moment. The appendices give the coefficients and the exact arithmetic
needed to verify the two quadratic estimates.

\

\noindent{\bf Disclosure of AI assistance.}
GPT was used as an assistive tool for literature search
and proof development.
The authors take full responsibility for all content of this paper.

\section{Curvature of the shrinking fibers}\label{criterion}

Let \((\Sigma,g)\) be a closed oriented surface of Gaussian curvature
\(K>0\) and let \((F,\gamma)\) be a closed Riemannian manifold of
dimension at least two and positive sectional curvature. An isometric connection on
\(\Sigma\times F\) is a horizontal distribution whose parallel maps
preserve \(\gamma\). For a positively oriented \(g\)-orthonormal
frame \((b,w)\), write
\[
  \mathcal F=-[b^H,w^H]^V,\qquad f=\gamma_y(\mathcal F(y),v),
                        \qquad v\in T_yF .
\]
The superscripts denote horizontal lift and vertical projection.
The bracket expression is tensorial in \(b,w\).
We call \((p,b,w,y,v)\), with \(p\in\Sigma\), a flag. A prime
denotes differentiation along the geodesic with initial velocity
\(b\), parallel translating \(b,w\), transporting \(y\) by the
connection and \(v\) by the differential of its parallel map.

Let \(\mathcal A(p,y,v)\) be smooth and quadratic in \(v\), and
use the same letter for its polarization. Make the connection
splitting orthogonal and prescribe
\begin{equation}\label{metric}
        g_\tau^H=\operatorname{pr}_1^*g,\qquad
        g_\tau^V=\tau\gamma-\tfrac12\tau^2\mathcal A .
\end{equation}
Compactness gives positive definiteness for all sufficiently small
\(\tau>0\). Auxiliary lengths use \(g\oplus\gamma\) in this splitting.

\begin{proposition}\label{test}
If on all flags with \(v\ne0\)
\begin{equation}\label{ineq}
                 \mathcal S=f^2-K^{-1}(f')^2+\mathcal A''>0 ,
\end{equation}
then \(g_\tau\) has strictly positive sectional curvature for all
sufficiently small \(\tau>0\).
\end{proposition}
\begin{proof}
This is the case \(U=0\) of~\cite[Proposition 6.1]{LXCP}, with the
vertical tensor there equal to \(\mathcal A\). We give the proof,
including the estimates for arbitrary planes.
Use Fermi coordinates \((s,q)\) along a unit speed geodesic of the
base. Transport fiber normal coordinates \(z\) along the geodesic
and then along the perpendicular geodesics. The metric takes the form
\[
 g_\tau=j^2ds^2+dq^2+h_{ij}(dz^i-B_s^i ds)(dz^j-B_s^j ds),
       \qquad h=\tau\gamma-\tau^2\mathcal A/2 .
\]
The horizontal lifts are \(\partial_s+B_s,\partial_q\). At \(q=0\)
we have \(j=1,\ j_q=0,\ j_{qq}=-K\) and \(B_s(s,0,z)=0\) for all
\(s,z\). Thus \(\mathcal F=\partial_q B_s\) there. The coefficients
of \(\gamma\) are independent of \(s,q\), and their first derivatives
vanish at the center of the fiber chart. Along \(q=0\) the flag
derivatives are taken with constant fiber coordinates.

At the center put \(X=\partial_s,\ Y=\partial_q,\ Z=\ell Y+v\)
and extend these vectors with constant components. We use
\(R(X,Z)=[\nabla_X,\nabla_Z]-\nabla_{[X,Z]}\). The curvature
numerator \(\mathcal K(X,Z)=\langle R(X,Z)Z,X\rangle_{g_\tau}\)
is
\begin{align*}
 &\partial_{XZ}g_\tau(X,Z)-\tfrac12\partial_{ZZ}g_\tau(X,X)
        -\tfrac12\partial_{XX}g_\tau(Z,Z)\\
 &\hspace{15mm}+|\nabla_X Z|^2-\langle\nabla_X X,\nabla_Z Z\rangle .
\end{align*}
Here
\[
 g_\tau(X,Z)=-h(B_s,v),\qquad g_\tau(X,X)=j^2+h(B_s,B_s),
 \qquad g_\tau(Z,Z)=\ell^2+h(v,v).
\]
Since \(B_s(s,0,z)=0\) identically in \(s,z\), we have
\(\partial_s\partial_v g_\tau(X,Z)=0\) and
\(\partial_Z B_s=\ell\mathcal F\) at the center.
In particular \(\partial_{ZZ}h(B_s,B_s)=2\ell^2h(\mathcal F,\mathcal F)\).
By the Koszul formula \(\nabla_X X=0\) there and the covector dual to
\(2\nabla_X Z\) in the \(s,q,z\) coordinates is
\[
  (0,h(\mathcal F,v),\alpha),\qquad
  \alpha=(\partial_s h)(v,\cdot)-\ell h(\mathcal F,\cdot).
\]
We obtain the exact identity
\begin{align*}
 \mathcal K(X,Z)
 &=K\ell^2-\ell\big(h(\mathcal F,v)\big)'
                -\ell^2h(\mathcal F,\mathcal F)\\
 &\quad+\tfrac14\tau^2\mathcal A''
       +\tfrac14\big(h(\mathcal F,v)^2+|\alpha|_{h^{-1}}^2\big).
\end{align*}
Put \(E=\tau\ell^2+\tau^2|\ell||v|+\tau^3|v|^2\).
Since \(\partial_s h=O(\tau^2)\) and
\(h^{-1}=\tau^{-1}\gamma^{-1}+O(1)\), the last squared norm is
\(O(E)\). Also \(h(\mathcal F,v)=\tau f+O(\tau^2|v|)\) through
one derivative. Collecting the errors and completing the square gives
\begin{equation}\label{mixedcompletion}
  \mathcal K(X,Z)=K\left(\ell-\frac{\tau f'}{2K}\right)^2
                 +\tfrac14\tau^2\mathcal S+O(E).
\end{equation}
All errors are uniform by compactness and smooth dependence of the
charts on their initial data. In \((\ell,\tau v)\) the leading terms
form a positive definite quadratic form independent of \(\tau\).
Use \eqref{ineq} when \(\tau v\ne0\) and \(K>0\) otherwise. Compactness
on \(\ell^2+|\tau v|^2=1\) and \(E\le2\tau(\ell^2+\tau^2|v|^2)\)
therefore give
\begin{equation}\label{mix}
          \mathcal K(X,\ell Y+v)\ge c_0(\ell^2+\tau^2|v|^2),
          \qquad c_0>0.
\end{equation}
The same bound holds for a reversed horizontal frame after changing
the sign of \(\ell\).

We give the estimates needed when both spanning vectors tilt.
Let \(\mathcal R(A\wedge B,C\wedge D)=\langle R(A,B)D,C\rangle\).
In auxiliary unit horizontal and vertical vectors the orders are
\begin{align*}
 \mathcal R(X\wedge Y,X\wedge Y)&=K+O(\tau),\\
 \mathcal R(HH,HV),\quad\mathcal R(HH,VV),\quad
       \mathcal R(HV,HV)&=O(\tau),\\
 \mathcal R(HV,VV)&=O(\tau^2),\\
 \mathcal R(VV,VV)&=\tau\mathcal R_\gamma+O(\tau^2).
\end{align*}
Here \(HH,HV,VV\) indicate the horizontal and vertical
types of the two arguments of each bivector. The first line
follows from \eqref{mixedcompletion} with \(\ell=1,v=0\).
All metric components with a vertical index are \(O(\tau)\)
with their derivatives, and so are vertical derivatives of
the horizontal components. Thus each first-kind Christoffel
symbol with a vertical index is \(O(\tau)\), and a contraction
in two vertical indices costs \(O(\tau^{-1})\). This proves the
second line. For the third line note that symbols with two
vertical and one horizontal index are \(O(\tau^2)\) at the
center. Indeed \(\partial_s h,\partial_q h=O(\tau^2)\), and
the mixed entries vanish on the entire central fiber.
In a vertical contraction with three free vertical indices
one symbol has two vertical and one horizontal index, the
other three vertical indices. In a horizontal contraction
one symbol again has two vertical and one horizontal index.
The second derivative terms contain either a horizontal
derivative of \(h\) or two vertical derivatives of a mixed
entry. These are \(O(\tau^2)\) and zero, respectively.
For four vertical indices the intrinsic curvature of
\(h=\tau(\gamma-\tau\mathcal A/2)\) has the displayed leading term, and
the additional horizontal contractions are \(O(\tau^4)\).

If a plane contains a horizontal direction, \eqref{mix}
already applies.
Otherwise diagonalize the quadratic form given by the squared
norm of horizontal projection on the plane in an auxiliary
orthonormal basis. The two horizontal projections are orthogonal
and hence so are the two vertical projections. The basis takes
the form
\[
 x X+u V_1,\quad zY+v_0 V_2,\qquad
 x^2+u^2=z^2+v_0^2=1,\quad x\ge z\ge0,\quad 0\le u\le v_0,
\]
where each pair \(X,Y\) and \(V_1,V_2\) is orthonormal, with
arbitrary orthonormal completion if a projection is zero.
If \(v_0<1/2\), the curvature numerator is
\(Kx^2z^2+O(\tau)\), which is uniformly positive for small \(\tau\)
since \(x\ge z>\sqrt{3}/2\). Otherwise write the bivector as the sum
of the following three terms, denoted in order by \(D_1,D_2,D_3\),
\[
 xX\wedge(zY+v_0 V_2),\qquad uz V_1\wedge Y,\qquad
 u v_0 V_1\wedge V_2 .
\]
Put \(a_1=xz,\ a_2=\tau xv_0,\ a_3=\sqrt{\tau}\,uv_0\).
By \eqref{mix} the first diagonal term is at least
\(c_0(a_1^2+a_2^2)\) and the second is nonnegative.
The third is at least \(\tfrac12(\min\sec_\gamma)a_3^2\)
for small \(\tau\). The curvature component estimates give
\begin{align*}
 |\mathcal R(D_1,D_2)|&\le C\tau xu(z^2+zv_0),\\
 |\mathcal R(D_1,D_3)|&\le Cxu(\tau zv_0+\tau^2v_0^2),\\
 |\mathcal R(D_2,D_3)|&\le C\tau^2u^2zv_0 .
\end{align*}
Since \(z\le 2v_0\), the sum of the absolute cross terms is bounded by
\[
  C'\big(\sqrt{\tau}\,a_1a_3+\sqrt{\tau}\,a_2a_3+\tau a_3^2\big)
  \le C''\sqrt{\tau}\,(a_1^2+a_2^2+a_3^2)
\]
for \(0<\tau\le 1\). These terms can be absorbed
uniformly. Since \(v_0\ge1/2\) and \(x^2+u^2=1\), the three
\(a_i\) cannot vanish simultaneously. This proves the proposition.
\end{proof}

\section{A moving direction on the two-sphere}\label{base}
The following calculation is recalled from~\cite[Section 2]{LX23}.

For \(p\in S^2\subset\mathbb R^3\), write \(\Pi_p\) for the orthogonal
projection to \(p^\perp\). Use
\begin{equation}\label{baseg}
 A_0=\operatorname{diag}(-1,0,1),\quad \mathcal B_p=\mathrm{Id}-\rho\,\Pi_p A_0|_{p^\perp},
 \qquad g_\rho(b,b)=|\mathcal B_p^{-1}b|^2,\qquad 0<\rho<1/2 .
\end{equation}
The eigenvalues of \(\mathcal B_p\) lie in \([1-\rho,1+\rho]\). The map
\(\mathcal I_p b=p\times \mathcal B_p^{-1}b\) is therefore an oriented isometry
from \((T_pS^2,g_\rho)\) to the Euclidean plane \(p^\perp\).
For a positively oriented \(g_\rho\)-orthonormal pair \(b,w\), put
\[
 N=\mathcal I_p b,\qquad \nu=p\times N=\mathcal I_p w .
\]
Then \(b=-\mathcal B_p\nu,\ w=\mathcal B_p N\), and \(N,\nu,p\) form a positive orthonormal
frame of \(\mathbb R^3\). All orthonormal pairs \(p,N\) occur. Along a
unit geodesic of \(g_\rho\),
\begin{equation}\label{flow}
       N'=\rho W(N),\qquad W(z)=(A_0z)\times z,\qquad K=1+O(\rho).
\end{equation}
Here \(N'\) is the derivative in the fixed ambient space. Smooth convergence
of \(g_\rho\) to the round metric gives the curvature estimate with all
fixed orders of derivatives. Henceforth take \(\rho\) small enough that
\(1/2<K<2\).

\paragraph{Derivation of the flow.}
Set \(A_*=-\rho A_0\), \(u=\mathcal B_p^{-1}b=-\nu\), and \(\xi=\mathcal B_p^{-1}u\).
Writing \(\nabla^0\) for the round connection, differentiation of
\(\Pi_p=\mathrm{Id}-pp^t\) on a round-parallel extension of a tangent
vector \(l\) gives
\[
  (\nabla^0_z \mathcal B)l=-(p\cdot A_*l)z-(z\cdot l)\Pi_p A_*p .
\]
In a variation with field \(z\), the derivative of the energy density
\(|\mathcal B_p^{-1}b|^2/2\) is
\(\langle\xi,\nabla^0_b z-(\nabla^0_z \mathcal B)u\rangle\).
Integration by parts for variations with fixed endpoints gives
\[
 \nabla^0_b\xi=(p\cdot A_*u)\xi+(p\cdot A_*\xi)u.
\]
Using \(b\cdot\xi=|u|^2=1\), we obtain
\begin{align*}
 \nabla^0_bu
   &=(\nabla^0_b \mathcal B)\xi+\mathcal B_p\nabla^0_b\xi\\
   &=-\Pi_p A_*p+(p\cdot A_*u)u=-(p\cdot A_*N)N .
\end{align*}
Thus \(N'=b\times u+p\times\nabla^0_bu
=(\nu\cdot A_*N)p-(p\cdot A_*N)\nu=N\times A_*N\), proving \eqref{flow}.

Write \(W\varphi=d\varphi(W)\) for differentiation along \(W\). Put
\[
  d=(1,1,1),\qquad \lambda=d\cdot N,\qquad
  \psi=d\cdot p,\qquad \chi=d\cdot\nu .
\]
In the round limit \(p'=-\nu,\ \nu'=p,\ N'=0\) in fixed ambient
coordinates. Thus \(\lambda^2+\psi^2+\chi^2=3\) and
\begin{equation}\label{height}
  \psi_b=-\chi+O(\rho),\qquad
  \psi_w=\lambda+O(\rho),\qquad
  \chi'=\psi+O(\rho),\qquad \lambda'=O(\rho).
\end{equation}
Here \(\psi_b=d\psi(b)\), \(\psi_w=d\psi(w)\). The errors are
\(O(\rho)\) through any fixed number of derivatives, by smooth
dependence of the geodesic vector field on \(\rho\) on the compact
space of pairs \((p,N)\).

\begin{lemma}\label{moment}
There is a trace-free symmetric matrix \(J_*\) such that for
\(\Psi(z)=z^tJ_*z\), the function \(W^2\Psi=W(W\Psi)\) is positive
on both \(\{\lambda=0\}\) and \(\{\lambda^2=3\}\) in \(S^2\).
\end{lemma}
\begin{proof}
For \(z=(u,v,l)\) take
\[
  \Psi(z)=16ul-3v^2-8v(u+l)+|z|^2 .
\]
The trace is zero. Since \(W=(-vl,2ul,-uv)\), the last term has
derivative zero. Differentiating twice before restricting to
\(l=-u-v\), and writing \(a=2u+v\), gives
\[
     W^2\Psi=\tfrac12\{4a^4+(a^2-3v^2)^2\}>0 .
\]
Indeed \(a=v=0\) would force \(z=0\). At either of
\(z=\pm d/\sqrt{3}\) we get \(W^2\Psi=16\).
\end{proof}

\section{The connection and a finite inequality}\label{conn}

Let a compact connected Lie group \(P_F\) act transitively by isometries
on \(F\). Equip its Lie algebra \(\mathfrak k\) with an invariant
inner product and write \(A^\#(y)=\frac{d}{du}|_0\exp(uA)y\).
For \(v\in T_yF\) define the \emph{tangent moment}
\(\xi=\xi(y,v)\in\mathfrak k\) by
\begin{equation}\label{momentdef}
             \langle \xi,A\rangle=\gamma_y(A^\#(y),v).
\end{equation}
Let \(\mathcal C\) be the image of this map. Transitivity implies
that \(\xi(y,v)=0\) only for \(v=0\). By compactness there are
constants \(0<a_0\le a_1\) with
\(a_0|v|\le|\xi|\le a_1|v|\). In particular \(\mathcal C\) is a
closed cone. Isometry invariance gives
\(\xi(gy,dg_y v)=\operatorname{Ad}_g\xi(y,v)\), so the cone is
invariant under the adjoint action.

\subsection{Equivariant data}
Choose a homomorphism \(\mathrm{SO}(3)\to P_F\). Denote the image
of \(C_a\colon x\mapsto a\times x\) under its differential by
\(T_a\). Let \(a\mapsto G_a\in\mathfrak k\) be an equivariant
linear map, so \([T_a,G_l]=G_{a\times l}\). Fix three real
coefficients \(\alpha_0,\alpha_1,\alpha_2\).
Define linear families \(L,B,R\) and a symmetric bilinear
family \(S\) by
\begin{align}
 L_{a\times l}&=[G_a,G_l],&
 B_a&=\alpha_0 T_a+\alpha_1 G_a+\alpha_2 L_a,\label{lin}\\
 W_{al}&=[G_a,B_l],&
 S_{al}&=\tfrac12(W_{al}+W_{la}),&
 \notag\\[-5pt]
 R_{a\times l}&=\tfrac12(W_{al}-W_{la}).
 \label{sym}
\end{align}
The vector field \(W\) of Section~\ref{base} has no subscripts and
is distinct from \(W_{al}\). The cross product identifies
\(\Lambda^2\mathbb R^3\) with \(\mathbb R^3\), so these definitions
are unambiguous. All families are equivariant. In particular
\([T_a,V_l]=V_{a\times l}\) for \(V=T,G,L,B,R\), and
\[
 [T_a,S_{uv}]=S_{a\times u,v}+S_{u,a\times v}.
\]
We have \(\sum_i S_{e_i e_i}=0\) in every orthonormal basis.
For the terms of \(B\) containing \(T,G\) this follows by equivariance
and skew symmetry of the bracket. For the term containing \(L\) it
is the Jacobi identity.

For \(V\in\mathfrak k\) put \(\widehat V(\xi)=\langle\xi,V\rangle\).
For a linear family \(a\mapsto V_a\) define
\(\mathfrak m(V)\in\mathbb R^3\) by
\(a\cdot\mathfrak m(V)=\widehat{V_a}\).
Let \(\mathsf S\) be the symmetric matrix with
\(a^t\mathsf S l=\widehat{S_{al}}\).
All these evaluations are on \(\xi\) unless otherwise specified.
Write
\begin{equation}\label{moments}
 x_2=\tfrac12(\widehat{S_{pp}}-\widehat{S_{\nu\nu}}),\qquad
 y_2=\widehat{S_{\nu p}},\qquad b_0=\tfrac12\widehat{S_{NN}},
 \qquad h=\widehat{B_N}.
\end{equation}
In particular \(\widehat{S_{pp}}=x_2-b_0\).

\subsection{Connection and curvature}
Give the trivial bundle with fiber \(\mathbb R^3\) the connection
making \(p\) parallel and differentiating \(\mathcal I Y\) as
\(\mathcal I\nabla^{g_\rho}Y\). Its transports are rotations.
Via the homomorphism these transports give a reference connection
\(\nabla^*\) on \(S^2\times F\). More explicitly, the connection
form on the trivial oriented three-plane bundle is
\(\mathfrak{so}(3)\)-valued in the fixed trivialization. Apply the
differential of the homomorphism to it and use the resulting form
on the product. Along a base geodesic, \(N,\nu,p\) are parallel for
the reference three-plane connection. Its curvature sends \(N\) to
\(-K\nu\), \(\nu\) to \(KN\) and \(p\) to zero. Thus the reference
curvature in \(\mathfrak k\) is \(-KT_p\).
Take \(0<s,q,\epsilon\le 1\). We put
\[
 c=\tfrac15,\qquad \beta=\tfrac7{10},\qquad
 \eta=s^5,\qquad t=s^6 .
\]
Define the connection by
\begin{equation}\label{connection}
\begin{split}
 \nabla&=\nabla^*+X,\qquad X_b=cT_N+\epsilon G_N+\epsilon^2 q V_b,\\
 V_b&=\psi B_N+\eta S_{Np}+t\psi(S_{\nu p}+\beta R_N),\\
 V_w&=\psi B_\nu+\eta S_{\nu p}+t\psi(-S_{Np}+\beta R_\nu).
\end{split}
\end{equation}
For arbitrary \(b\), use \(N=\mathcal I_p b\), \(\nu=p\times N\).
Both are linear in \(b\). The value on \(w\) follows by replacing
\((N,\nu)\) by \((\nu,-N)\). For a local connection form \(A\), the
horizontal lift is \((b,-A(b)^\#)\). The infinitesimal fields of a
left action satisfy \([U^\#,V^\#]=-[U,V]^\#\). It follows that
\(\mathcal F\) is the infinitesimal field of
\(dA(b,w)+[A(b),A(w)]\), with the sign used in
Proposition~\ref{test}. In a reference-parallel frame the moment
satisfies \(\xi'=-[X_b,\xi]\) by equivariance of \eqref{momentdef}.
Consequently
\begin{equation}\label{diff}
  (\widehat V)'=\widehat{[X_b,V]}+\widehat{V'}
\end{equation}
where \(V'\) differentiates only the explicit coefficients.

The Lie algebra curvature evaluated on \(b,w\) is
\(-KT_p+(d^{\nabla^*}X)(b,w)+[X_b,X_w]\).
For the exterior derivative, put
\[
 D_b=B_N+t(S_{\nu p}+\beta R_N),\qquad
 D_w=B_\nu+t(-S_{Np}+\beta R_\nu).
\]
The forms \(b\mapsto T_N,G_N,S_{Np},D_b\) are parallel for the
induced reference connection. Indeed \(\mathcal I\) is parallel by
construction, \(p\) and the cross product are parallel, and the
families are equivariant. Antisymmetrizing the covariant derivative
on the torsion-free base therefore gives
\[
       (d^{\nabla^*}X)(b,w)=\epsilon^2 q(\psi_bD_w-\psi_wD_b).
\]
For the bracket term we use
\begin{align*}
 [S_{Np},T_p]&=-S_{\nu p},&
 [S_{Np},T_\nu]&=S_{pp}-S_{NN},\\
 [S_{\nu p},T_p]&=S_{Np},&
 [S_{\nu p},T_\nu]&=-S_{N\nu},&
 [T_N,-S_{Np}]&=S_{N\nu}.
\end{align*}
The two terms with \(t\psi S\) in the bracket with \(cT\) cancel.
The two with \(\eta S\) give \(c\eta(2S_{pp}-S_{\nu\nu}-S_{NN})=3c\eta S_{pp}\).
For \(J=G,B,R\) the identity
\([T_N,J_\nu]+[J_N,T_\nu]=2J_p\) supplies the other cross terms
with \(T\). Putting \(k=h+t\beta\widehat{R_N}\) gives
\begin{align}
 f={}&(c^2-K)\widehat{T_p}+2c\epsilon\widehat{G_p}
                    +\epsilon^2\widehat{L_p}\notag\\
     &+\epsilon^2q\big\{\psi_b\widehat{B_\nu}
              -\psi_w k+2c\psi\widehat{B_p}+3c\eta\widehat{S_{pp}}\notag\\
     &\hspace{19mm}+t\psi_b(-\widehat{S_{Np}}+\beta\widehat{R_\nu})
       -t\psi_w y_2 +2c\beta t\psi\widehat{R_p}\big\}
                    +O(\epsilon^3 q)|v| . \label{curv}
\end{align}
The omitted Lie algebra element is
\(\epsilon^3q([G_N,V_w]+[V_b,G_\nu])+\epsilon^4 q^2[V_b,V_w]\).
The same error bound holds through one derivative by \eqref{diff}.

\subsection{A quadratic form for the faster rotation}\label{fast}
We record the rational inequality of \cite[Section 3]{LX4}.
Its role is to estimate the part of \eqref{ineq} which survives
under the rotation generated by \(cT_N\).
Consider thirteen independent real coordinates
\[
     (P,U,z,a,b_*,l,m),\qquad P,U\in\mathbb R^4
\]
with the entries of each column numbered \(0,1,2,3\).
The symbol \(b_*\) here denotes a scalar. Set \(e_0=(1,0,0,0)^t\) and
\[
 D=\begin{pmatrix}
 c&1&0&1\\0&c&1&0\\0&0&c&0\\0&0&0&2c
 \end{pmatrix}.
\]
Let \(\Omega=(P,U,z,a,b_*,l,m)\) denote the full list of coordinates.
Write \(\mathcal D\) for differentiation along the linear system
\begin{equation}\label{system}
\begin{aligned}
 \mathcal D P&=-DU+(1-\beta)m e_0,&
 \mathcal D U&= DP-(1+\beta)a e_0,&
 \mathcal D z&=0,\\
 \mathcal D a&=-l+cm,& \mathcal D b_*&=m-cl,\\
 \mathcal D l&=a+cb_*,& \mathcal D m&=-b_*-ca .
\end{aligned}
\end{equation}
Define
\begin{align*}
 f_*&=(c^2-1)P_0+2cP_1+P_2+3cP_3+z+(1-\beta)b_*-2c\beta a,\\
 V_*&=(P_0,P_1,P_2,P_3,z,a,b_*)^t,\\
 |\Omega|^2&=|P|^2+|U|^2+z^2+a^2+b_*^2+l^2+m^2.
\end{align*}
In particular \(f_*=-P_0-\mathcal D^2P_0+z\).

\begin{lemma}\label{fastlemma}
There is a rational quadratic form \(\Phi\) in the seven entries of
\(V_*\) such that whenever \(ab_*=lm\),
\begin{equation}\label{estimate}
 f_*^2-(\mathcal D f_*)^2+\mathcal D^2\Phi(V_*)
                \ \ge\ \tfrac1{20000}|\Omega|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Take \(\Phi\) as specified in \eqref{fastdata} in Appendix~\ref{code}.
Subtract the right side of \eqref{estimate} from the left side
and add \(52(ab_*-lm)/10^5\).
The matrix of the resulting form on all thirteen variables has
thirteen positive pivots by Appendix~\ref{code}. To form the matrix,
use \(\mathcal D M=J^tM+MJ\) for a quadratic form with matrix \(M\),
where \(J\) is the coefficient matrix in \eqref{system}.
This proves the inequality since the added expression is zero on
the indicated locus.
\end{proof}

\section{A sufficient condition for the slower rotation}\label{reduction}

At fixed \(N\), let \(\mathcal G\) differentiate functions of
\(\xi\in\mathfrak k\) along
\(\xi\mapsto\operatorname{Ad}_{\exp(-uG_N)}\xi\) at \(u=0\).
Thus \((\mathcal G\mathfrak m(B))\cdot a=\widehat{W_{Na}}\).
Whenever a quadratic form is called invariant below, invariance
under the chosen \(\mathrm{SO}(3)\) is meant.

\begin{proposition}\label{sufficient}
Use the equivariant data of Section~\ref{conn}. Suppose that a constant
\(\mathrm{SO}(3)\)-invariant quadratic form \(Q\) on \(\mathfrak k\)
satisfies \(\mathcal G^2Q(\xi)>0\) on every nonzero \(\xi\in\mathcal C\)
with
\begin{equation}\label{conditions}
\begin{gathered}
 \mathfrak m(T),\ \mathfrak m(G),\ \mathfrak m(L)\ \in\mathbb R N,
 \qquad \mathfrak m(B)=0,\\
 \mathcal G\mathfrak m(B)=0,\qquad \mathsf S=0.
\end{gathered}
\end{equation}
It suffices to check one unit \(N\).
Then \eqref{connection} and the correction \eqref{cometric} give a metric satisfying
Proposition~\ref{test} on \(S^2\times F\), for arbitrarily small
\(\rho>0\).
\end{proposition}

\subsection{The vertical correction}
\noindent\textit{Proof of Proposition~\ref{sufficient}.}
If \(r\in\mathrm{SO}(3)\) and \(\bar r\in P_F\) is its image, then
\(G_{rN}=\operatorname{Ad}_{\bar r}G_N\). Conjugating the curve
defining \(\mathcal G\) thus preserves the value of \(\mathcal G^2Q\)
under simultaneous rotation of \(N,\xi\). The cone and the equations
\eqref{conditions} are preserved as well. This reduces the hypothesis
on \(Q\) to one \(N\). The curvature inequality itself will be proved
for all base frames. Take positive constants \(\kappa,\sigma\), to be
fixed below. For every
\(\xi=\xi(y,v)\) set
\begin{align}
 M&=\mathfrak m(B)+t\beta\mathfrak m(R),&
 Z&=t\beta\mathsf S+C_M,\notag\\
 \mathcal P&=\operatorname{tr}\big(J_*(4t^2\beta^2\mathsf S^2-Z^tZ)\big).
 \label{basecorr}
\end{align}
The vector \(M\) and matrix \(\mathsf S\) are expressed in the fixed
ambient coordinates here. Put
\begin{align}
 \widetilde a&=-t\psi\widehat{R_p},&
 \widetilde b&=-t\widehat{S_{p,p\times d}},&
 \widetilde z&=-d\cdot M+\beta(\widetilde b-\widetilde a),\notag\\
 \widetilde V&=\left(\frac{\widehat{T_p}}{q\epsilon^2},
  \frac{\widehat{G_p}}{q\epsilon},\frac{\widehat{L_p}}q,
  \eta\widehat{S_{pp}},\widetilde z,\widetilde a,\widetilde b\right)^t .
 \label{vtilde}
\end{align}
We take in \eqref{metric}
\begin{equation}\label{cometric}
 \mathcal A=\epsilon^4 q^2\{\Phi(\widetilde V)+\kappa\rho^{-2}\mathcal P\}
      +\epsilon^2 q^2\{\tfrac12 s^8|\mathfrak m(B)|^2+\sigma t^2 Q(\xi)\}.
\end{equation}
For fixed positive parameters all these functions are smooth.
The seven entries in \eqref{vtilde} and all entries of \(M,\mathsf S\)
are linear in \(\xi\), hence \(\mathcal A\) is quadratic in \(v\).
Only \(p\), the fixed vector \(d\), the fixed matrix \(J_*\) and the
fiber variables occur in the formula. In particular it is independent
of the base test direction \(b\).

\subsection{The order of the limits}
We prove the proposition by successively choosing
\[
     \kappa,\quad \rho,\quad \sigma,\quad s,\quad q,\quad \epsilon
\]
sufficiently small in this order. The proof tests possible failures
in reverse order. Define
\begin{align}
 (P_0,P_1,P_2,P_3)
  &=\left(\frac{\widehat{T_p}}{q\epsilon^2},
       \frac{\widehat{G_p}}{q\epsilon},\frac{\widehat{L_p}}q,\eta x_2\right),
       \notag\\
 (U_0,U_1,U_2,U_3)
  &=\left(\frac{\widehat{T_\nu}}{q\epsilon^2},
       \frac{\widehat{G_\nu}}{q\epsilon},\frac{\widehat{L_\nu}}q,\eta y_2\right).
       \label{cols}
\end{align}
We regard these lists as columns.
The sign of \(\mathcal S\) is unchanged by rescaling \(v\) by a positive
constant. At fixed \(y\) normalize by
\begin{equation}\label{norm}
 |P|^2+|U|^2+h^2+|g_1|^2+|\zeta|^2=1,\qquad
 g_1=s^4\mathcal G\mathfrak m(B)(\xi),\qquad \zeta=t\xi .
\end{equation}
This normalization is possible since \(\zeta\ne0\) for \(v\ne0\).
The tuple \((P,U,h,g_1,\zeta)\) lies on a fixed unit sphere. The base
frame and \(y\) also range over compact spaces. For fixed \(s>0\)
we have \(a_0|v|\le|\xi|\le t^{-1}=s^{-6}\). We will use this bound
only with its explicit dependence on \(s\).

In the calculations below, take a sequence with
\(\mathcal S/(q^2\epsilon^4)\le0\) and \(\epsilon\to0\), keeping
the earlier parameters fixed. Pass to convergent subsequences.
Next take \(q\to0\) in the collection of possible limiting data and
then \(s\to0\) in the resulting collection. We keep the same symbols
for limits when the meaning is clear. To justify these successive
tests, suppose that for fixed \(\kappa,\rho,\sigma\) the required
successive choices fail. Then there are arbitrarily small \(s>0\)
for each of which arbitrarily small \(q>0\) admit a sequence of
failures with \(\epsilon\to0\). For each such pair \((s,q)\) take
an \(\epsilon\)-limit first. For each such \(s\) take a \(q\)-limit
of these limits, and finally let \(s\to0\). Compactness of the
listed variables at each step and the estimates below would give
a nonpositive final limit. All derivatives are computed before the
corresponding limit is taken.

\subsection{The first two limits}
In the \(\epsilon\)-limit the first two pairs in \eqref{cols} give
\(\mathfrak m(T),\mathfrak m(G)\in\mathbb R N\). In the \(q\)-limit the
third pair gives \(\mathfrak m(L)\in\mathbb R N\), whence
\(\mathfrak m(B)=hN\) by \eqref{lin}. At fixed \(s\) the unscaled
moments, through two derivatives in the reference frame, are governed
in both limits by \(cT_N\). Indeed \(X_b\to cT_N\) there with its
first explicit derivative, so this follows from \eqref{diff}.
The transverse pair for any vector family rotates with speed \(c\).
In particular the transverse components of \(\mathfrak m(B)\)
and their first two derivatives vanish in the \(q\)-limit.
The scalars \(h,k,b_0\) are constant through two derivatives, and
\[
 x_2'=-2c y_2,\qquad y_2'=2c x_2,\qquad
 (\widehat{S_{N\nu}})'=c\widehat{S_{Np}},\quad
 (\widehat{S_{Np}})'=-c\widehat{S_{N\nu}} .
\]
Here and below an identity through two derivatives means that the
values and the first two derivatives at the tested flag are the
ones obtained from the stated motion.

For the scaled rows we must retain terms from \(X_b-cT_N\).
Using \eqref{diff}, after these two limits we obtain
\begin{equation}\label{rows}
\begin{aligned}
 P_0'&=-cU_0-U_1-U_3+
        t\psi(\widehat{S_{Np}}-\beta\widehat{R_\nu}),\\
 U_0'&=cP_0+P_1+P_3-3\eta b_0+
        t\psi(-\widehat{S_{N\nu}}+\beta\widehat{R_p}),\\
 P_1'&=-cU_1-U_2,\qquad U_1'=cP_1+P_2,\\
 P_2'&=-cU_2,\qquad U_2'=cP_2,\qquad
 P_3'=-2cU_3,\qquad U_3'=2cP_3 .
\end{aligned}
\end{equation}
For clarity, the first two lines follow by using
\([G_N,T_p]=-G_\nu\), \([G_N,T_\nu]=G_p\) and expanding
\([V_b,T_p]\), \([V_b,T_\nu]\). For example, the term
\(\eta(\widehat{S_{pp}}-\widehat{S_{NN}})\) in \(U_0'\) equals
\(P_3-3\eta b_0\). The additional terms in those lines before
the limits are \(-\psi\widehat{B_\nu}\) and \(\psi\widehat{B_p}\),
respectively. They vanish through one derivative in the \(q\)-limit.
In the next pair \([G_N,G_p]=-L_\nu\) and \([G_N,G_\nu]=L_p\)
give the displayed couplings. The omitted terms are
\(\epsilon\widehat{[V_b,G_p]}\) and \(\epsilon\widehat{[V_b,G_\nu]}\).
The remaining errors satisfy
\begin{align*}
 |P_2'+cU_2|+|U_2'-cP_2|&\le C(\epsilon/q+\epsilon^2)|\xi|,\\
 |P_3'+2cU_3|+|U_3'-2cP_3|&\le C\eta\epsilon|\xi|.
\end{align*}
Indeed the brackets with \(X_b-cT_N\) in these rows carry factors
\(1/q\) and \(\eta\), respectively. Differentiating each error once
preserves its bound by \eqref{diff}, since \(X_b\) and its explicit
derivative are bounded. This justifies differentiating \eqref{rows}
once more in the successive limits.
In \eqref{curv}, divide by \(q\epsilon^2\). In the two limits
the result through one derivative is
\begin{align}
 f_0={}&(c^2-K)P_0+2cP_1+P_2-\psi_w k
                       +3c(P_3-\eta b_0)\notag\\
 &+t\{\psi_b(-\widehat{S_{Np}}+\beta\widehat{R_\nu})
                      -\psi_w y_2+2c\beta\psi\widehat{R_p}\}.
                    \label{f0}
\end{align}

For any constant invariant quadratic form \(Q_0\) let
\(\mathcal T,\mathcal V\) be the derivations defined as for
\(\mathcal G\), with \(T_N,V_b\) in place of \(G_N\).
Reference transport preserves \(Q_0\). We have
\[
 Q_0''=(c\mathcal T+\epsilon\mathcal G+\epsilon^2q\mathcal V)^2 Q_0
                         +\epsilon^2q\mathcal V'Q_0 .
\]
The explicit derivative \(\mathcal V'\) uses the reference derivative
of \(V_b\). We have \(\mathcal T Q_0=0\), and
\([T_N,G_N]=0\) implies \(\mathcal T\mathcal G=\mathcal G\mathcal T\).
Thus the terms of orders zero and one vanish. Consequently the
successive \(\epsilon,q\) limit of
\(\epsilon^{-2}Q_0''\) is \(\mathcal G^2 Q_0\). Indeed the additional
order-two terms after division are
\(q(c\mathcal T\mathcal V+c\mathcal V\mathcal T+\mathcal V')Q_0\),
bounded by \(Cq|v|^2\) at fixed \(s\).
In particular the product rule gives
\[
 \tfrac12\mathcal G^2|\mathfrak m(B)|^2
   =|\mathcal G\mathfrak m(B)|^2+
      \mathfrak m(B)\cdot\mathcal G^2\mathfrak m(B).
\]
Multiplying by \(s^8\), using \(\mathfrak m(B)=hN\) and
\(t^2\mathcal G^2 Q(\xi)=\mathcal G^2 Q(\zeta)\), we find that
the limiting inequality of a failing sequence is
\begin{align}
 0\ \ge\ {}&f_0^2-K^{-1}(f_0')^2+
       (\Phi(\widetilde V))''+\kappa\rho^{-2}\mathcal P''
       +|g_1|^2\notag\\
 &+s^8h\,N\cdot\mathcal G^2\mathfrak m(B)(\xi)
           +\sigma\mathcal G^2Q(\zeta).
 \label{failq}
\end{align}
The \(N\) in the last scalar product is held fixed by \(\mathcal G\).

\subsection{The last limit and the moving direction}
Let \(s\to0\). Since \(\mathcal G^2\mathfrak m(B)\) is linear in
\(\xi\) with bounded coefficients and \(|h|\le 1\), the term in
\eqref{failq} with coefficient \(s^8\) is bounded by \(Cs^8/t=Cs^2\).
After the preceding two limits we have \(\mathfrak m(B)=hN\).
Also \(N\cdot\mathcal G\mathfrak m(B)=\widehat{S_{NN}}=2b_0\).
Together with \eqref{cols}, \eqref{norm} and \(t=s\eta=s^6\), these
identities give, for every remaining \(s>0\),
\[
 \mathfrak m(B)(\zeta)=thN,\qquad
 \mathcal G\mathfrak m(B)(\zeta)=s^2g_1,\qquad
 2\eta b_0=s\,N\cdot g_1,\qquad
 (t x_2,t y_2)=s(P_3,U_3).
\]
The first two identities, the axial conditions on \(T,G,L\) and
closedness of \(\mathcal C\) show that the limit \(\zeta\) lies in
\(\mathcal C\) and satisfies \eqref{conditions} except possibly
\(\mathsf S(\zeta)=0\). The last two identities give
\(t b_0\to0,\ t x_2\to0,\ t y_2\to0\). By trace freeness the
matrix \(\mathsf S(\zeta)\) has zero diagonal and zero \(\nu,p\)
entry in the frame \(N,\nu,p\). Write
\[
 H=u_1\nu+u_2p,\qquad
 u_1=\widehat{S_{N\nu}}(\zeta),\qquad u_2=\widehat{S_{Np}}(\zeta).
\]
From \(\widehat{W_{N\nu}}(\zeta)=\widehat{W_{Np}}(\zeta)=0\) and
\eqref{sym} we get
\[
 \widehat{R_p}(\zeta)=-u_1,\qquad
 \widehat{R_\nu}(\zeta)=u_2 .
\]
In particular
\begin{equation}\label{rank1}
 \mathsf S(\zeta)=NH^t+HN^t,\qquad
 M=kN+\beta(u_2\nu-u_1p),\qquad
 k=h+\beta\widehat{R_N}(\zeta).
\end{equation}
These identities hold through two derivatives. Indeed, after the
\(\epsilon\)- and \(q\)-limits, the rotation about \(N\) in the reference
frame governs both \(\xi\) and \(t\xi\) for each fixed \(s\).
As \(s\to0\), only the bounded moments of \(\zeta=t\xi\) and the
bounded scalar \(h\) enter \eqref{rank1}. The components \(u_1,u_2\) obey
\(u_1'=cu_2,\ u_2'=-cu_1\), and all the zero conditions used in
\eqref{rank1} are preserved under that rotation. The limiting value
of \(h\) is constant in the reference frame. Passing to fixed ambient
coordinates applies the same moving frame to both sides of the identities.

Since \(C_{H\times N}=NH^t-HN^t\), the limiting matrix in
\eqref{basecorr} is \(Z=2\beta NH^t+kC_N\).
Using \(N^t C_N=0\) and \(C_N^t C_N=I-NN^t\) gives
\[
 4\beta^2\mathsf S(\zeta)^2-Z^tZ
       =(4\beta^2|H|^2+k^2)NN^t-k^2 I .
\]
Therefore, by the trace-free property of \(J_*\), constancy of
\(k,|H|^2\), and \eqref{flow}, in this limit
\begin{equation}\label{basevalue}
     \rho^{-2}\mathcal P''=(k^2+4\beta^2|H|^2)W^2\Psi(N).
\end{equation}
Here \(\rho>0\) is fixed throughout the successive limits.

The remaining scalars of \eqref{system} are
\begin{equation}\label{side}
   a=\psi u_1,\quad b_*=\chi u_2,\quad l=\chi u_1,\quad m=\psi u_2,
             \qquad z=-\lambda k .
\end{equation}
Thus \(ab_*=lm\). Since \(p\times d=\lambda\nu-\chi N\),
\eqref{rank1} gives \(\widetilde b=b_*\), \(\widetilde a=a\)
and \(d\cdot M=\lambda k+\beta(b_*-a)\).
It follows from \eqref{vtilde} that \(\widetilde V=V_*\) through
two derivatives in the limit. In particular
\(\eta\widehat{S_{pp}}=P_3-\eta b_0\) tends to \(P_3\).

\subsection{Strict positivity and the choice of constants}
Define
\[
    \mathcal E=|P|^2+|U|^2+k^2+|H|^2 .
\]
In the limit, substituting \eqref{rank1} into \eqref{rows} gives
the \(P,U\) equations of \eqref{system} exactly. By \eqref{side}
and \(u_1'=cu_2,\ u_2'=-cu_1\), the remaining five components of
\(\Omega'-\mathcal D\Omega\), in the order \(z,a,b_*,l,m\), are
\[
 \big(-\lambda' k,\;(\psi_b+\chi)u_1,\;(\chi'-\psi)u_2,\;
               (\chi'-\psi)u_1,\;(\psi_b+\chi)u_2\big).
\]
In \eqref{f0} the last line tends to
\((\beta-1)\psi_b u_2-2c\beta\psi u_1\). Thus at the limit
\[
 f_0-f_*=(1-K)P_0+(\lambda-\psi_w)k+(\beta-1)(\psi_b+\chi)u_2 .
\]
All the error coefficients in these two displays are \(O(\rho)\)
through one derivative by \eqref{flow} and \eqref{height}. The
variables \(P,U,k,u_1,u_2\) and their first derivatives are bounded
by \(C\sqrt{\mathcal E}\), by the limiting equations. For the
constant matrix \(J\) of \eqref{system}, writing
\(r=\Omega'-J\Omega\) gives \(\Omega''-J^2\Omega=Jr+r'\).
It follows that
\begin{align*}
 |\Omega'-\mathcal D\Omega|+|\Omega''-\mathcal D^2\Omega|
  &\le C\rho\sqrt{\mathcal E},\\
 |f_0-f_*|+|f_0'-\mathcal D f_*|&\le C\rho\sqrt{\mathcal E}.
\end{align*}
For the second line we used the linearity of \(f_*\) in \(\Omega\).
Since \(\Phi\) is quadratic, its second derivative is the sum of
\(2\Phi(V_*')\) and \(2\Phi(V_*,V_*'')\), with the polarized form
in the second term. It differs from \(\mathcal D^2\Phi(V_*)\) by
at most \(C\rho\mathcal E\). The same bound holds for the error
in replacing \(f_0^2-K^{-1}(f_0')^2\) by
\(f_*^2-(\mathcal D f_*)^2\), since \(K^{-1}=1+O(\rho)\).
These bounds are uniform even where \(\lambda^2=0\) or \(3\).

Finally \(z^2=\lambda^2k^2\) and
\[
 a^2+b_*^2+l^2+m^2=(\psi^2+\chi^2)(u_1^2+u_2^2)
                   =(3-\lambda^2)|H|^2 .
\]
Using Lemma~\ref{fastlemma} and \eqref{basevalue}, the limiting
right hand side of \eqref{failq} is at least
\begin{align}
      &\tfrac1{20000}\{|P|^2+|U|^2+
             \lambda^2 k^2+(3-\lambda^2)|H|^2\}
                  +|g_1|^2\notag\\
      &\qquad+\kappa(k^2+4\beta^2|H|^2)W^2\Psi(N)
                 -C\rho\mathcal E+\sigma\mathcal G^2Q(\zeta).
                   \label{lower}
\end{align}

We use the following elementary compactness argument twice. If
\(A,B\) are continuous on a compact space, \(A\ge0\), and \(B>0\)
wherever \(A=0\), then \(A+\theta B>0\) for all sufficiently small
\(\theta>0\). Indeed \(B>0\) on a neighborhood of the zero set,
and on the compact complement \(A\) has positive minimum while
\(B\) is bounded.

By Lemma~\ref{moment} this argument makes the two functions
\[
  \frac{\lambda^2}{20000}+\kappa W^2\Psi,\qquad
  \frac{3-\lambda^2}{20000}+4\kappa\beta^2 W^2\Psi
\]
strictly positive on \(S^2\) for all sufficiently small
\(\kappa>0\). Fix such a \(\kappa\). Let \(\mu>0\) be the minimum
of \(1/20000\) and the two minima on \(S^2\). Take \(\rho>0\)
so small that \(C\rho<\mu/2\). Expression \eqref{lower} is then
bounded below by
\[
       c_0\mathcal E+|g_1|^2+\sigma\mathcal G^2Q(\zeta),
                \qquad c_0>0 .
\]
To choose \(\sigma\), consider all oriented orthonormal frames
\((N,\nu,p)\) and all tuples \((P,U,h,g_1,\zeta)\) satisfying
\[
     |P|^2+|U|^2+h^2+|g_1|^2+|\zeta|^2=1 .
\]
Here \(h,g_1,\zeta\) are limiting coordinates. Only the unit sphere
equation from \eqref{norm} is imposed at this step. The definitions
there involving the unscaled \(\xi\) are used only for \(s>0\).
Require also \(\zeta\in\mathcal C\), the first line of
\eqref{conditions} at \(\zeta\), and \(\mathcal G\mathfrak m(B)(\zeta)=0\).
Define \(H\) from the two off-diagonal entries as above and set
\(k=h+\beta\widehat{R_N}(\zeta)\). Impose
\(\mathsf S(\zeta)=NH^t+HN^t\). These are closed conditions on a
compact space independent of \(\sigma\), and the resulting set
contains every possible limiting tuple.

On the zero set of \(c_0\mathcal E+|g_1|^2\) we have
\(P=U=0,\ k=0,\ H=0,\ g_1=0\). Therefore
\(\mathsf S(\zeta)=0\). If \(\zeta=0\) then \(h=k=0\), contradicting
the unit sphere equation. Hence the hypothesis of the proposition
gives \(\mathcal G^2Q(\zeta)>0\) on this zero set. The compactness
argument above gives strict positivity for all sufficiently small
\(\sigma>0\).
This contradicts \eqref{failq} in the last limit. As explained after
\eqref{norm}, we may then fix \(s,q,\epsilon\) successively small.
Taking \(\tau>0\) sufficiently small in Proposition~\ref{test} proves
Proposition~\ref{sufficient}.\hfill\(\square\)

\begin{corollary}\label{more}
It suffices in Proposition~\ref{sufficient} to require
\(\mathcal G^2 Q>0\) on the nonzero elements of \(\mathcal C\) satisfying
\eqref{conditions} and the additional equations
\begin{equation}\label{extra}
                         \mathcal G\mathsf S=0 .
\end{equation}
\end{corollary}
\begin{proof}
The Frobenius norm squared \(|\mathsf S|^2\) is an invariant quadratic
form on \(\mathfrak k\). On the set in \eqref{conditions} we have
\[
          \mathcal G^2|\mathsf S|^2
                     =2|\mathcal G\mathsf S|^2 .
\]
Restrict to unit elements of \(\mathcal C\) and unit \(N\), a compact set.
The right hand side is nonnegative, and on its zero set subject to
\eqref{conditions} we have \(\mathcal G^2 Q>0\). By compactness
\(\mathcal G^2(|\mathsf S|^2+\delta Q)>0\) on the whole constrained
unit set for every sufficiently small \(\delta>0\). Homogeneity
allows us to use \(|\mathsf S|^2+\delta Q\) in place of \(Q\) in
Proposition~\ref{sufficient}. This choice precedes all small
parameters of that proposition.
\end{proof}

For the two applications fix \(N=e_3\), and use numerical subscripts
for evaluation at the standard basis vectors of \(\mathbb R^3\).
Write \(D_G=\operatorname{ad}G_3\) and collect the five independent
entries of the trace-free symmetric family in the list
\[
  \mathcal L=(S_{33},S_{13},S_{23},S_{11}-S_{22},S_{12}).
\]
By symmetry and the trace identity, \(\mathsf S=0\) is equivalent to
orthogonality to this list. Conditions \eqref{conditions}
and \eqref{extra} are precisely \(\xi\in E\), where
\begin{equation}\label{allrows}
 E=\operatorname{span}\{T_1,T_2,G_1,G_2,L_1,L_2,
          B_i,D_G B_i\ (1\le i\le3),\ \mathcal L,D_G\mathcal L\}^\perp .
\end{equation}
For any symmetric matrix \(Q\) in orthonormal coordinates we have
\begin{equation}\label{Qidentity}
 \mathcal G^2 Q(\xi)=
       \langle [D_G,[D_G,Q]]\xi,\xi\rangle ,
\end{equation}
where \(Q(\xi)=\langle Q\xi,\xi\rangle\). Indeed the transported
matrix is \(e^{uD_G}Qe^{-uD_G}\), since \(D_G\) is skew.

\section{The quaternionic projective plane}\label{hp}

We take \(P_F=\operatorname{PSp}(3)\) acting on right quaternionic
lines in \(\mathbb H^3\). Its Lie algebra is \(\mathfrak{sp}(3)\),
the skew-Hermitian quaternionic matrices. Use the metric \(\gamma\)
induced by the Hopf submersion from the unit sphere \(S^{11}\).
It has sectional curvature at least one by the submersion formula.
The invariant inner product on the Lie algebra will be
\(\langle A,C\rangle=-\tfrac12\operatorname{Re}\operatorname{tr}(AC)\).
At a unit representative \(z\) of a point and a horizontal lift \(v\)
of a tangent vector, \(z^*v=0\), the moment in \eqref{momentdef} is
\begin{equation}\label{quatmoment}
             \xi=vz^*-zv^* .
\end{equation}
Indeed \(\operatorname{Re}\operatorname{tr}(AC)=
\operatorname{Re}\operatorname{tr}(CA)\) follows entrywise from
\(\operatorname{Re}(ab)=\operatorname{Re}(ba)\) for quaternions.
Using \(A^*=-A\), we obtain
\[
 -\tfrac12\operatorname{Re}\operatorname{tr}((vz^*-zv^*)A)
   =\operatorname{Re}(v^*Az).
\]
Only the horizontal projection of \(Az\) contributes, so this is
the required pairing. If \(v\ne0\), then \(\xi z=v\),
\(\xi v=-|v|^2 z\), and \(\xi\) vanishes on the quaternionic
orthogonal complement of these vectors. Thus \(\xi^*\xi\) acts by
\(|v|^2\) on their quaternionic span and by zero on its complement.
The three quaternionic singular values are \(|v|,|v|,0\).

\subsection{The generators}
Write \(i,j,k\) for the quaternionic units, with \(ij=k\), and
put \(a=\sqrt3/2\). Define
\[
 T_1=\begin{pmatrix}0&a&0\\-a&j&0\\0&0&j/2\end{pmatrix},\qquad
 T_3=\operatorname{diag}(3i/2,i/2,i/2),\qquad T_2=[T_3,T_1].
\]
Thus \(T_2\) has entries \(ai\) at \(12,21\) and diagonal
\((0,k,k/2)\). Matrix multiplication gives
\([T_1,T_2]=T_3,\ [T_2,T_3]=T_1\). This representation of the Lie
algebra integrates to \(\mathrm{SU}(2)\) in \(\mathrm{Sp}(3)\).
The nontrivial element of the covering kernel over \(\mathrm{SO}(3)\)
maps to \(\exp(2\pi T_3)=-I\). It acts trivially on the projective
plane, giving the required \(\mathrm{SO}(3)\) action.

Write \(T_l=\operatorname{diag}(U_l,t_l)\) in blocks of sizes \(2,1\).
For a column \(u\in\mathbb H^2\) put
\[
 O(u)=\begin{pmatrix}0_{2\times2}&u\\-u^*&0\end{pmatrix},\qquad
 E_1=\binom{ai}{k/2},\qquad E_2=\binom{-a}{-j/2},\qquad
 E_3=\binom{0}{1}.
\]
Take
\begin{equation}\label{quatchoice}
                  G_l=O(E_l),\qquad B=-T+G+L .
\end{equation}
The three columns \(U_1 E_l-E_l t_1\) are \(0,E_3,-E_2\),
and \(U_3 E_l-E_l t_3\) gives \(E_2,-E_1,0\). The equations for
\(T_2\) follow by Jacobi. This proves equivariance.
Also \([G_1,G_2]=\operatorname{diag}(3i/2,i/2,-i)\), so by
equivariance \(L_l=\operatorname{diag}(U_l,-2t_l)\) for every \(l\).
Only the \(L\) term in \(B\) contributes to the symmetric part \(S\).
The upper right block of \([G_l,L_m]\) is
\(-2E_l t_m-U_m E_l=-3E_l t_m-E_{e_m\times e_l}\), where
\(E\) with a vector subscript denotes the linear extension of the
three columns. Symmetrization therefore gives
\[
          S_{lm}=-\tfrac32 O(E_l t_m+E_m t_l).
\]
In particular the columns defining the five members of \(\mathcal L\)
are, in the order used in \eqref{allrows},
\begin{equation}\label{quatcolumns}
 \binom{0}{-3i/2},\quad
 \binom{3a/4}{-9j/8},\quad
 \binom{3ai/4}{-9k/8},\quad
 \binom{-3ak}{0},\quad
 \binom{3aj/2}{0}.
\end{equation}

\begin{lemma}\label{quatker}
The subspace \(E\) in \eqref{allrows} contains no nonzero moment of
\(\mathbb{HP}^2\).
\end{lemma}
\begin{proof}
For two off-diagonal matrices the inner product is
\(\langle O(u),O(v)\rangle=\operatorname{Re}(u^*v)\).
Thus for \(\xi\in E\) the off-diagonal \(2\)-by-\(1\) block is
orthogonal over \(\mathbb R\) to \(E_1,E_2\) and the columns
\eqref{quatcolumns}. They span the seven-dimensional orthogonal
complement of \(E_3\).
Indeed the last two give the \(j,k\) entries of the first component
and the first gives the \(i\) entry of the second. The column \(E_2\) and the second column in \eqref{quatcolumns}
span the real component of the first slot and the \(j\) component
of the second. The column \(E_1\) and the third column in
\eqref{quatcolumns} do the same for the \(i,k\) components. Thus this block
is \((0,r)^t\) with \(r\in\mathbb R\).
Since \(T_l-L_l=\operatorname{diag}(0,3t_l)\), the equations for
\(T_1,T_2,L_1,L_2\) put the last diagonal entry in \(\mathbb R i\)
and make the upper block orthogonal to \(U_1,U_2\).

For \(u,w\in\mathbb H\), direct multiplication gives
\[
 \left[G_3,O\binom{u}{w}\right]=
  \begin{pmatrix}0&u&0\\-\bar u&2\operatorname{Im}w&0\\
        0&0&-2\operatorname{Im}w\end{pmatrix}.
\]
The last two columns in \eqref{quatcolumns} now force the \(j,k\)
components of \(\xi_{12}\) to vanish by the equations for \(D_G\mathcal L\).
For \(x\) the real component of \(\xi_{12}\) and \(y\) the \(j\)
component of \(\xi_{22}\), the \(U_1,D_G S_{13}\) equations are
\[
                2ax+y=0,\qquad (3a/2)x-(9/4)y=0 .
\]
They give \(x=y=0\). The same equations hold for the \(i\) component
of \(\xi_{12}\) and the \(k\) component of \(\xi_{22}\), by
\(U_2,D_G S_{23}\). The \(D_G S_{33}\) equation identifies the two
remaining \(i\) components of \(\xi_{22},\xi_{33}\). Denote their common
coefficient by \(u_0\). Finally \(\langle \xi,B_3\rangle=0\) gives
\(2r-3u_0/2=0\). We have proved that
\begin{equation}\label{qres}
 \xi=\begin{pmatrix}
 u&0&0\\ 0&i u_0&3u_0/4\\0&-3u_0/4&i u_0
 \end{pmatrix},\qquad u\in\operatorname{Im}\mathbb H .
\end{equation}
The bottom block is complex skew-Hermitian in the copy
\(\mathbb R+\mathbb R i\). Its eigenvalues there are
\(7i u_0/4\) and \(i u_0/4\). A complex unitary diagonalization
is also quaternionic unitary, so the singular values of the full
matrix are
\[
                  |u|,\qquad 7|u_0|/4,\qquad |u_0|/4 .
\]
If \(u_0\ne0\), the last two are nonzero and unequal. If \(u_0=0\),
the full matrix has rank at most one. Neither case permits the
singular values of a nonzero moment in \eqref{quatmoment}.
\end{proof}

Lemma~\ref{quatker} makes the test of Corollary~\ref{more}
vacuous. Taking the zero form in that corollary thus yields
\(Q(\xi)=|\mathsf S(\xi)|^2\) in Proposition~\ref{sufficient}.

\section{The Cayley plane}\label{op}
\subsection{Tangent moments and roots}
Use the compact symmetric pair
\[
 F=\mathbb{OP}^2=F_4/\operatorname{Spin}(9),\qquad
 \mathfrak k=\mathfrak f_4=\mathfrak{so}(9)\oplus\Delta_9 .
\]
Here \(F_4\) denotes the compact group and \(\Delta_9\) the real spin
module of dimension \(16\). We use standard facts about this
rank-one symmetric space and its isotropy representation
\cite{Baez,Helgason}. Normalize the invariant inner product on
\(\mathfrak f_4\) to be \(-\tfrac12\operatorname{tr}(AB)\) on
\(\mathfrak{so}(9)\). Its restriction to \(\Delta_9\) defines the
symmetric metric \(\gamma\). In this normalization the curvature
numerator at the origin on \(u,v\in\Delta_9\) is \(|[u,v]|^2\).
It is positive for linearly independent \(u,v\), since the rank is one.

Under \(T_o F=\Delta_9\), differentiation of the quotient map at
the identity is the orthogonal projection to \(\Delta_9\). Hence
\(A^\#(o)=\operatorname{pr}_{\Delta_9}A\), and for \(v\in\Delta_9\)
its pairing with \(v\) equals \(\langle A,v\rangle\). Equivariance
of \eqref{momentdef} now gives
\[
                 \xi(go,dg_o v)=\operatorname{Ad}_g v .
\]
A maximal torus of \(\operatorname{Spin}(9)\) is also maximal in
\(F_4\). In the four rotation coordinates on its Lie algebra, with
coordinate forms \(\varepsilon_1,\ldots,\varepsilon_4\), the roots are
\begin{equation}\label{roots}
 \begin{array}{ll}
  \text{long} & \pm\varepsilon_i\pm\varepsilon_j\quad(i<j),\\
  \text{short} & \pm\varepsilon_i,\quad
      \tfrac12(\pm\varepsilon_1\pm\varepsilon_2
                     \pm\varepsilon_3\pm\varepsilon_4).
 \end{array}
\end{equation}
We use real weights, so the eigenvalues of the compact infinitesimal
action are \(i\) times their values. The half-integral roots are
the weights of the spin summand, and signs are independent.
The real plane for a pair of opposite spin weights lies in
\(\Delta_9\). This plane and the associated coroot line span a
compact Lie algebra \(\mathfrak{su}(2)\). Its connected subgroup
acts on that three-space by the full rotation group, so each
vector in the plane is conjugate to a vector on the coroot line.
The action of \(\operatorname{Spin}(9)\) on the unit sphere in
\(\Delta_9\) is transitive, as we verify below. Thus every nonzero
tangent moment is conjugate to a nonzero multiple of a short coroot.
If the moment belongs to a fixed Cartan subalgebra, it lies on a
short coroot line there. Indeed the intersection of an adjoint
orbit with that Cartan subalgebra is a Weyl group orbit, and the
Weyl group preserves root lengths.

\subsection{Coordinates for the connection}
Use the lexicographic tensor basis of
\(\mathbb R^9=\mathbb R^3\otimes\mathbb R^3\), numbered \(1,\ldots,9\).
The first \(36\) orthonormal coordinates of \(\mathfrak f_4\)
are given by
\[
 E_{rs}=e_r e_s^t-e_s e_r^t,\qquad 1\le r<s\le9 ,
\]
in lexicographic order. Identify the remaining \(16\) coordinates
isometrically with \(\mathbb O\oplus\mathbb O\).
To specify every sign, use \(\mathbb O=\mathbb H\oplus\mathbb H\) with
\[
              (a,b)(c,d)=(ac-\bar d b,\ da+b\bar c).
\]
Use \(1,i,j,k\) in the first and then the second quaternionic slot,
giving the ordered basis \(u_1,\ldots,u_8\). For left multiplication
\(L^{\mathbb O}_u\) form the symmetric Clifford matrices
\[
 P_1=\operatorname{diag}(I_8,-I_8),\qquad
 P_{r+1}=\begin{pmatrix}0&L^{\mathbb O}_{u_r}\\
                     (L^{\mathbb O}_{u_r})^t&0\end{pmatrix}
                          \quad (1\le r\le 8).
\]
The norm identity of \(\mathbb O\) gives
\(P_r P_s+P_s P_r=2\delta_{rs} I\) by polarization.
The spin action is \(\pi(E_{rs})=P_rP_s/2\). In particular
\([\pi(E_{rs}),P_s]=P_r\) and
\([\pi(E_{rs}),P_r]=-P_s\), fixing the sign convention.
These matrices realize the real spin representation. Indeed the
even real Clifford algebra in dimension nine is
\(\operatorname{Mat}_{16}(\mathbb R)\), so its unital action here
gives the irreducible real spin module. The invariant inner product
on that module is unique up to scale. We may thus identify it with
the isotropy module by an isometric intertwiner.

For the transitivity used above, take \(u=(1,0)\) in
\(\mathbb O\oplus\mathbb O\). The eight vectors
\(\pi(E_{1,r+1})u=(0,-\bar u_r/2)\), \(1\le r\le8\), span the
second summand. The seven vectors
\(\pi(E_{2,r+1})u=(\bar u_r/2,0)\), \(2\le r\le8\), span the
imaginary part of the first. Thus the orbit has tangent space
\(u^\perp\) and is open in \(S^{15}\). It is closed by compactness,
so it is the whole sphere.

The bracket in the compact symmetric pair is determined by
\begin{equation}\label{fbracket}
 [A,u]=\pi(A)u,\qquad
 [u,v]=\sum_{r<s}\langle\pi(E_{rs})u,v\rangle E_{rs}
 \quad(A\in\mathfrak{so}(9),\ u,v\in\Delta_9)
\end{equation}
and the ordinary matrix bracket on \(\mathfrak{so}(9)\).
Indeed \([\Delta_9,\Delta_9]\subset\mathfrak{so}(9)\) and invariance
gives \(\langle [u,v],A\rangle=\langle [A,u],v\rangle\).
This fixes the coefficient as well as the sign of the second bracket.

Let the rotation group act on the two tensor factors simultaneously,
so that
\[
       T_i=C_{e_i}\otimes I_3+I_3\otimes C_{e_i},\qquad i=1,2,3.
\]
Under rotations about \(e_3\), the complex weights on a single
factor are \(1,0,-1\). Their pairwise sums give rotation speeds
\(2,1,1,0\) on four mutually orthogonal two-planes, with one
additional fixed line. The sum \(2+1+1\) is even. Thus the generator
of \(\pi_1(\mathrm{SO}(3))\) maps trivially to
\(\pi_1(\mathrm{SO}(9))\), and the homomorphism lifts to
\(\operatorname{Spin}(9)\).

Define \(G_3\) by its \(36\) and \(16\) coordinates as follows.
The first two rows concatenate to give the first summand.
\begin{equation}\label{gdata}
\begin{aligned}
 &(4,0,1,0,0,0,0,0,0,0,1,0,0,0,-2,0,0,2,\\
 &\phantom{(}0,1,0,4,0,0,0,2,0,0,0,0,-1,0,0,1,0,0),\\
 &(0,1,0,-7,0,7,0,-1,1,0,9,0,9,0,-1,0).
\end{aligned}
\end{equation}
Put
\begin{equation}\label{opchoice}
       G_1=[T_2,G_3],\qquad G_2=[G_3,T_1],\qquad
                         B=153T+191G+5L .
\end{equation}
The following lemma includes the equivariance check, so all families
of Section~\ref{conn} are defined by these choices.

\subsection{A quadratic form and its kernel}
Set
\begin{equation}\label{subspaces}
 \begin{aligned}
 K_i&=\operatorname{ad} T_i,\qquad Z=K_3,\qquad D_G=\operatorname{ad}G_3,\\
 \mathfrak h&=\ker D_G,\qquad W_3=\ker(Z^2+9I),\qquad
 h_*=\operatorname{pr}_{\mathfrak h}B_3,\\
 Y&=(\mathfrak h\cap B_3^\perp)\oplus W_3 .
 \end{aligned}
\end{equation}
We have reused \(Z\) for the infinitesimal rotation on
\(\mathfrak f_4\). The space \(E\) is given by \eqref{allrows}.

\begin{lemma}\label{opfinite}
The family \(G\) is equivariant. The spaces \(E,\mathfrak h,W_3,Y\)
have dimensions \(33,4,4,7\), respectively. Moreover
\[
      Y\subset E,\qquad [h_*,W_3]=0,\qquad
                    \operatorname{rank}(\operatorname{ad}h_*)=42 .
\]
There exists an \(\mathrm{SO}(3)\)-invariant quadratic form \(Q_*\)
on \(\mathfrak f_4\) such that \(\mathcal G^2 Q_*\) restricts to a
positive semidefinite form on \(E\) with kernel exactly \(Y\).
\end{lemma}

\begin{proof}
We give the full rational calculation in Appendix~\ref{opcalculation}.
For the first assertion we check the nine brackets
\([T_i,G_j]=G_{e_i\times e_j}\) directly.
The matrix of the restricted form in \eqref{Qidentity} has
\(26\) positive pivots on a complement of \(Y\) and vanishes
on \(Y\times E\).
\end{proof}

\begin{lemma}\label{opavoid}
The subspace \(Y\) contains no nonzero tangent moment of
\(\mathbb{OP}^2\).
\end{lemma}
\begin{proof}
Since \(\mathfrak f_4\) has rank four, the centralizer of \(G_3\)
contains a Cartan subalgebra of dimension four. By
Lemma~\ref{opfinite} it equals that Cartan subalgebra
\(\mathfrak h\). It contains \(T_3\) by equivariance.
We may choose the coordinates \eqref{roots} on \(\mathfrak h\)
so that \(T_3=(2,1,1,0)\). Indeed the Cartan subalgebra in
\(\mathfrak{so}(9)\) adapted to the four rotation planes, and
\(\mathfrak h\), are both Cartan subalgebras in the centralizer
of \(T_3\). Conjugating by the identity component of this centralizer
takes one to the other and fixes \(T_3\).

On the real plane of a root \(\alpha\), the operator \(Z^2\)
acts by \(-\alpha(T_3)^2\). All short roots in \eqref{roots} have
absolute value at most \(2\) on \((2,1,1,0)\). The only roots with
value \(3\) are \(\alpha=\varepsilon_1+\varepsilon_2\) and
\(\beta=\varepsilon_1+\varepsilon_3\). Thus \(W_3\) is the sum
of the two corresponding real root planes. Both roots are long. Since
\([h_*,W_3]=0\), we have \(\alpha(h_*)=\beta(h_*)=0\).
The root \(\alpha-\beta=\varepsilon_2-\varepsilon_3\) is also
long and vanishes on \(h_*\). These three real root planes together
with \(\mathfrak h\) account for \(6+4=10\) dimensions. By
Lemma~\ref{opfinite} this is the full centralizer of \(h_*\).
Consequently no short root vanishes on \(h_*\).

Every \(\xi\in Y\) commutes with \(h_*\) and is orthogonal to \(h_*\).
For the first summand of \(Y\) this follows from the definition of
the orthogonal projection. For the other it follows from
\(W_3\perp\ker Z\) and Lemma~\ref{opfinite}. Conjugate \(\xi\) into
\(\mathfrak h\) by the connected centralizer of \(h_*\), using
conjugacy of maximal tori in that compact connected group. This
preserves orthogonality to \(h_*\). If \(\xi\) were a nonzero tangent
moment, its conjugate would be a nonzero multiple of a short
coroot \(\gamma^\vee\) in \(\mathfrak h\). Orthogonality to
\(h_*\) would give \(\gamma(h_*)=0\), since \(\gamma^\vee\) is a
nonzero multiple of the metric dual of \(\gamma\). This contradicts
the count of root planes above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For \(\mathbb{HP}^2\) use Lemma~\ref{quatker}. For
\(\mathbb{OP}^2\), Lemmas~\ref{opfinite} and \ref{opavoid} imply
\(\mathcal G^2 Q_*(\xi)>0\) on every nonzero element of
\(\mathcal C\cap E\). In this case take
\(Q=|\mathsf S|^2+\delta Q_*\) with sufficiently small \(\delta>0\)
in Proposition~\ref{sufficient}, as justified by Corollary~\ref{more}.

After fixing \(Q\), choose the positive parameters successively
small in the order
\[
     \kappa,\quad \rho,\quad \sigma,\quad s,\quad q,\quad
     \epsilon,\quad \tau .
\]
Use the base metric \eqref{baseg}, the connection \eqref{connection},
the correction \eqref{cometric} and the blocks \eqref{metric}.
By Section~\ref{reduction}, \(\rho>0\) can be taken arbitrarily
small after \(\kappa\) is fixed, so \(g_\rho\) can be chosen in the
prescribed \(C^\infty\) neighborhood. The construction takes place
on the product because the reference
connection uses a fixed trivialization and the perturbation is
a global \(\mathfrak k\)-valued one-form.
By Proposition~\ref{test} every two-plane has positive sectional
curvature. The horizontal block gives the submersion assertion.
The symmetric metrics and group actions are analytic in their
standard analytic structures. The formulas for the base, reference
connection, moments, and both metric blocks use analytic operations
with invertible matrices and fixed constants. Thus the resulting
metrics are real analytic.
\end{proof}

\appendix
\section{The thirteen-variable inequality}\label{code}

In the order of the entries of \(V_*\) in Lemma~\ref{fastlemma}, take
\begin{equation}\label{fastdata}
 \Phi(V_*)=10^{-5}V_*^t C V_* .
\end{equation}
The upper triangle of the symmetric matrix \(C\) is
\[
\begingroup
\setlength{\arraycolsep}{2.5pt}
\begin{pmatrix}
1151893&-6239465&15598645&-3743680&-2400449&523758&-540621\\
&62594513&-312472264&26325750&25011046&-2946352&3035767\\
&&2736004565&-80429014&-187652492&7475424&-7697637\\
&&&14151271&9377180&-1751041&1804911\\
&&&&0&-1115665&1150394\\
&&&&&240023&-247640\\
&&&&&&255518
\end{pmatrix}
\endgroup
\]
The lower triangle is determined by symmetry.

For clarity, let \(J\) be the \(13\)-by-\(13\) matrix of
\eqref{system} in the order \(P,U,z,a,b_*,l,m\), with all four
entries of each vector in increasing index order. Let \(r_*\)
be the row of \(f_*\) and \(V\) the matrix sending the column of
variables to \(V_*\). Write \(H=V^tCV/10^5\) and
\(\partial H=J^t H+HJ\). With \(e_a,e_{b_*},e_l,e_m\) the
corresponding coordinate columns, put \(A=e_a e_{b_*}^t-e_l e_m^t\).
The matrix used in the proof of Lemma~\ref{fastlemma} is
\[
 r_*^t r_* - (r_*J)^t(r_*J)+\partial^2 H
         -\frac{I}{20000}+\frac{26}{10^5}(A+A^t).
\]
Starting with the first diagonal entry at each step, replace
\(\left(\begin{smallmatrix}a&u^t\\u&M\end{smallmatrix}\right)\)
by \(M-uu^t/a\). This step splits off the square
\(a(x+u^ty/a)^2\) in the quadratic form on \((x,y)\).
Rational elimination in the stated order gives thirteen positive
pivots. The smallest is the eleventh, equal to
\[
             \frac{5978685670354720559}{298767915233847130000000}
                       >\frac{2001}{10^8}.
\]
This proves positive definiteness. 

\section{Rational verification for the Cayley plane}\label{opcalculation}
We give the data and elimination steps for Lemma~\ref{opfinite}.
Every matrix in this appendix is rational. For a matrix \(A\) let
\(\mathcal N(A)\) denote the following matrix of nullspace columns.
Take the reduced row echelon form of \(A\), order free variables
by increasing column index, and set one free variable in turn to
\(1\) with the others \(0\). Solve for the pivot variables and
multiply each resulting column by the least positive common
denominator of its entries. The last step is needed in the
definition of \(M_j\) below.

\subsection{The Lie algebra and the constrained space}
For \(x=(A,u)\) use the following matrix in the basis of
Section~\ref{op}. Formula \eqref{fbracket} gives
\[
 \operatorname{ad}x=
   \begin{pmatrix}H_A&R_u^t\\-R_u&\pi(A)\end{pmatrix},
 \qquad
 (H_A)_{:,rs}=\operatorname{coord}([A,E_{rs}]),\qquad
 (R_u)_{:,rs}=\pi(E_{rs})u .
\]
Here \(\operatorname{coord}\) lists the strictly upper triangular
entries in lexicographic order, and \({:,rs}\) denotes the column
with label \(rs\). For the \(T_i\) and \(G_i\) in
Section~\ref{op} the three rows of brackets
\(([T_i,G_j])_{j=1}^3\) are
\[
 (0,G_3,-G_2),\qquad(-G_3,0,G_1),\qquad(G_2,-G_1,0).
\]
They verify equivariance since the rotation group is connected.
Compute \(L_1,L_2,L_3\) from \eqref{lin} in cyclic order, then \(B,S\)
from \eqref{opchoice} and \eqref{sym}.

Let \(A_E\) have as rows the transposes of the vectors in
\eqref{allrows}, and use \(\binom{A}{B}\) for vertical concatenation.
Put
\[
 U_E=\mathcal N(A_E),\qquad
 U_H=\mathcal N(D_G),\qquad
 U_W=\mathcal N(Z^2+9I),
\]
\[
 U_Y=\left(\mathcal N\!\binom{D_G}{B_3^t}\ \ U_W\right),\qquad
 h_*=U_H(U_H^t U_H)^{-1}U_H^tB_3 .
\]
Straight row reduction and multiplication give
\[
\begin{array}{c|rrrrr}
  A & A_E &D_G &Z^2+9I &U_Y &\operatorname{ad}h_*\\ \hline
  \operatorname{rank} A &19&48&48&7&42
\end{array}
\qquad
\begin{aligned}
 A_E U_Y&=0,\\
 (\operatorname{ad}h_*)U_W&=0,\\
 ZU_H&=0 .
\end{aligned}
\]
These are the required dimension and centralizer assertions.

\subsection{The invariant matrix}
Define \(C_0=\sum_{i=1}^3 K_i^2\) with \(K_i\) as in \eqref{subspaces}.
For \(j=1,2,3\), respectively, the matrices
\[
       M_j=\mathcal N\binom{C_0+j(j+1)I}{Z}
\]
have \(6,4,2\) columns. As a check of the coordinate conventions,
\(G_3=M_1(2,2,-1,1,9,-1)^t\). Use the following lower triangular
matrices \(A_j\), with blank entries equal to zero.
\[
\begingroup
\setlength{\arraycolsep}{3pt}
 A_1=\begin{pmatrix}
 -112315\\
 -44550&-24389\\
 -128829&57110&-46596\\
 20137&108602&-9333&-25734\\
 122263&-82913&143218&69140&221119\\
 -55535&-46585&-44790&-5316&-140812&4776
 \end{pmatrix},
\endgroup
\]
\[
 A_2=\begin{pmatrix}
 -28790\\
 10602&-18234\\
 -2887&11317&-3067\\
 -21720&14105&7186&-553
 \end{pmatrix},
 \qquad
 A_3=\begin{pmatrix}25768&\\-34850&8343\end{pmatrix}.
\]
Define the symmetric matrix by the following recursion.
\begin{equation}\label{opmatrix}
 \begin{aligned}
 Q_0&=\sum_{j=1}^3(2j+1)M_j\frac{A_j+A_j^t}{2}M_j^t,\\
 Q_l&=Q_{l-1}+\frac{1}{l(l+1)}
                 \sum_{i=1}^3[K_i,[K_i,Q_{l-1}]],\qquad 1\le l\le6,\\
 Q_*&=Q_6,\qquad H_*=[D_G,[D_G,Q_*]] .
 \end{aligned}
\end{equation}
The recursion uses only the three infinitesimal rotations. It
preserves symmetry since each \(K_i\) is skew. To check the result
we use direct multiplication, which gives
\[
     [K_i,Q_*]=0\quad(1\le i\le3),\qquad U_Y^t H_* U_E=0.
\]
The three commutator equalities give invariance under
\(\exp(uK_i)\), and these rotations generate the connected rotation
group in this representation. For the final check
start with the seven columns of \(U_Y\) and append columns of
\(U_E\) from left to right whenever they increase the rank. With
indices starting at one, the columns appended are
\[
  1,2,3,4,6,7,11,13,14,16,17,18,19,20,21,22,23,24,25,26,27,28,29,30,31,33.
\]
Let \(V\) consist of these \(26\) columns. The matrix \((U_Y\ V)\)
has rank \(33\). To check positivity quantitatively, put
\[
   P_\perp=I-U_Y(U_Y^t U_Y)^{-1}U_Y^t,\qquad
   R=V^t(H_*-20000P_\perp)V .
\]
Applying the elimination rule of Appendix~\ref{code} to \(R\) in
the indicated column order gives \(26\) strictly positive pivots.
Write \(\xi=U_Ya+Vb\) for any \(\xi\in E\). The identity
\(U_Y^tH_*U_E=0\) and the fact that \(P_\perp\) projects onto
\(Y^\perp\) give
\[
  \mathcal G^2 Q_*(\xi)-20000\,\operatorname{dist}(\xi,Y)^2=b^t Rb .
\]
Thus the left side is positive off \(Y\) and zero on \(Y\).
This completes the proof of Lemma~\ref{opfinite}.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Chongqing University of Technology}\par
\smallskip
\begin{tabular}{@{}ll@{}}
Kefeng Liu & \href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}\\[2pt]
Hao Xu & \href{mailto:haoxu@cqut.edu.cn}{\texttt{haoxu@cqut.edu.cn}}
\end{tabular}
\end{minipage}
\end{document}